\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclarePairedDelimiter\norm{\lVert}{\rVert}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf{1}}
\hypersetup{pdftitle={Bounded deviations, invariant half-lines and vanishing discount for Bellman operators},
    pdfsubject={Contributor: Sławomir Borzdyński}}

\begin{document}
\title[Bounded deviations for Bellman operators]
{Bounded deviations, invariant half-lines and vanishing discount for Bellman operators}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 27, 2026}
\thanks{\textbf{AI disclosure.} This paper, including all proofs, was generated entirely by AI under the contributor's supervision.
OpenAI Codex was used for research, writing and proof review.}

\begin{abstract}
    For a finite-state Bellman operator, bounded deviations from a linear drift imply asymptotic periodicity of the centered iterates.
    The possible periods are exactly the orders of permutations preserving the drift vector.
    A two-state analytic example answers a question of Cannarsa, Gaubert, Mendico and Quincampoix negatively.
    Both centered iterates and centered discounted values converge, yet there is no invariant half-line.
    Conversely, even when the orbit of zero follows an invariant half-line after one step, the centered discounted values need not converge.
    For a fixed orbit we characterize all their cluster sets and realize each of them with smooth data and positive costs.
    Under bounded deviations, the drift alone forces convergence of a given centered discounted coordinate exactly when its drift is maximal or uniquely minimal.
    Three states are necessary and sufficient for nonconvergence in this class.
\end{abstract}
\subjclass[2020]{Primary 90C40, Secondary 47H09}
\keywords{Bellman operator, invariant half-line, vanishing discount, value iteration, Markov decision process}
\maketitle

\section{Introduction}

Let $T:\R^d\to\R^d$ be a Bellman operator in the sense of \cite[Definition~7.1]{CaGaMeQu2024}.
Thus $T$ is order preserving, each coordinate is concave, and
$$
    T(x+c\one)=T(x)+c\one\qquad(c\in\R),
$$
where $\one$ is the all-ones vector.
The order is coordinatewise and the norm is the maximum norm.
Comparison with $y\pm\norm{x-y}_\infty\one$ shows that $T$ is nonexpansive.
Our examples have the form
\begin{equation}\label{eq:control}
    T_i(x)=\min_{a\in A_i}\left(r_i(a)+\sum_j P_{ij}(a)x_j\right)
\end{equation}
with compact control sets, continuous costs and continuous probability rows.

Given $\eta\in\R^d$, write
\begin{equation}\label{eq:centering}
    w_n(x)=T^n(x)-n\eta,\qquad
    b_\alpha=v_\alpha-\frac{\eta}{\alpha},\qquad
    v_\alpha=T((1-\alpha)v_\alpha).
\end{equation}
Throughout, $0<\alpha<1$ and $\beta=1-\alpha$.
The discounted equation has a unique solution by contraction.
We abbreviate $w_n(0)$ to $w_n$.
An invariant half-line with base $u$ and direction $\eta$ means the exact identity
\begin{equation}\label{eq:ray}
    T(u+s\eta)=u+(s+1)\eta\qquad(s\geq0)
\end{equation}
for real $s$, as in \cite[Definition~6.2]{CaGaMeQu2024}.
It implies boundedness of both $w_n$ and $b_\alpha$ \cite[Proposition~6.4]{CaGaMeQu2024}.

In Remark~7.12 of \cite{CaGaMeQu2024}, Cannarsa, Gaubert, Mendico and Quincampoix ask whether boundedness of $w_n$ implies \eqref{eq:ray} in finite dimensions.
We use the numbering of arXiv:2306.07234v2 throughout.
Theorem~\ref{thm:bellman-counterexample} gives a negative answer even when $w_n(x)$ converges geometrically, uniformly over all terminal vectors $x$, and $b_\alpha$ tends to zero faster than any power of $\alpha$.
In Section~\ref{sec:two} we give exact two-state criteria and a second example with polynomial control data.

Our first general result describes what bounded deviations do imply.
We call a sequence asymptotically periodic with period $p$ if it differs by a null sequence from a $p$-periodic sequence.
The least such $p$ is its least asymptotic period.

\begin{theorem}\label{thm:periods}
    Suppose that $(w_n)$ is bounded.
    Then $(b_\alpha)$ is bounded as $\alpha\downarrow0$, and there is a permutation $\sigma$ of the states preserving $\eta$ such that every $(w_n(x))$ is asymptotically periodic with period $\operatorname{ord}(\sigma)$.
    For fixed $\eta$, the possible least asymptotic periods of $(w_n)$ as $T$ varies are exactly the orders of permutations preserving $\eta$.
    In particular, if the coordinates of $\eta$ are distinct, $w_n(x)$ converges for every $x$.
\end{theorem}

For scalar drift, centering amounts to iterating a single map.
Akian and Gaubert \cite[Corollaries~5.6 and~5.7]{AkGa2001} classify periods and prove convergence along multiples of the cyclicity for convex monotone homogeneous maps with an eigenvector.
We apply their result to a limiting operator after changing signs in both its argument and its value.
The main step is to pass from this autonomous iteration to the time-dependent recursion for $w_n(x)$, without a summability assumption on the errors.

The picture for $b_\alpha$ is different.
We write $\mathcal C(T,\eta)$ for its set of cluster points as $\alpha\downarrow0$.
The next theorem fixes the \emph{entire} orbit of zero.

\begin{theorem}\label{thm:clusters}
    Let $m\geq1$, $B>0$, and fix
    $$
        B<\eta_0<\eta_1\leq\cdots\leq\eta_m<\eta_{m+1},\qquad
        w=(0,-B,\ldots,-B,0)\in\R^{m+2}.
    $$
    Among Bellman operators satisfying
    \begin{equation}\label{eq:prescribed}
        T^n(0)=n\eta+w\qquad(n\geq1),
    \end{equation}
    the possible sets $\mathcal C(T,\eta)$ are exactly
    $$
        \{0\}\times K\times\{0\},
        \qquad
        \varnothing\ne K\subseteq[-B,0]^m
        \quad\text{compact and connected}.
    $$
    Every such set is realized by \eqref{eq:control} with $A_i=[0,1]$, strictly positive $C^\infty$ costs and $C^\infty$ transition probabilities.
    The realizing operators satisfy \eqref{eq:ray} with $u=w$.
\end{theorem}

For $m=1$ the middle coordinate can have the full interval $[-B,0]$ as its cluster set.
More generally, we can determine from the drift alone which coordinates must converge, without specifying the orbit.

\begin{theorem}\label{thm:forced}
    Fix $\eta\in\R^d$ and a state $i$.
    The following are equivalent.
    \begin{enumerate}
        \item For every Bellman operator with $(T^n(0)-n\eta)$ bounded, $b_{\alpha,i}$ converges as $\alpha\downarrow0$.
        \item Either $\eta_i=\max_j\eta_j$ or $\eta_i<\eta_j$ for every $j\ne i$.
    \end{enumerate}
    At a unique minimum the limit is zero.
    When the second condition fails, any nonempty closed interval in $[-1,0]$ can occur as the cluster set of $b_{\alpha,i}$ with all other corrections identically zero.
\end{theorem}

Thus, for fixed $\eta$, every operator with bounded deviations has convergent $b_\alpha$ if and only if at most one state lies strictly below the maximum drift.
In particular three states are necessary and sufficient for nonconvergence under bounded deviations.
These statements concern the correction in \eqref{eq:centering}.
In all cases of Theorem~\ref{thm:periods} the leading limits $T^n(0)/n$ and $\alpha v_\alpha$ are both $\eta$.

\section{A two-state counterexample}

In Remark~7.11 of \cite{CaGaMeQu2024} the logarithmic example has an unbounded deviation $\log(n+1)$.
A scalar translation of the same soft maximum occurs in \cite[Remark~3]{AlGaKaSk2024}.
We separate the diagonal growth rates in the underlying triangular matrix and use the minimum convention.
The logarithmic transformation and the entropy cost are standard \cite[\S3]{AkGaGrGu2019}.

\begin{theorem}\label{thm:bellman-counterexample}
    Define
    $$
        T(x,y)=\bigl(-\log(2e^{-x}+2e^{-y}),y\bigr),
        \qquad \eta=(-\log2,0).
    $$
    Then $T$ is real analytic, monotone, additively homogeneous, coordinatewise concave and nonexpansive in the maximum norm.
    It is a two-state Bellman operator with compact controls and continuous bounded costs.
    For every $(x,y)\in\mathbb R^2$,
    $$
        T^n(x,y)-n\eta
        \longrightarrow\bigl(-\log(e^{-x}+2e^{-y}),y\bigr).
    $$
    For each $0<\alpha<1$, let $v_\alpha$ be the unique solution of
    $$
        T((1-\alpha)v_\alpha)=v_\alpha.
    $$
    Then
    $$
        v_\alpha-\frac{\eta}{\alpha}\longrightarrow0
        \qquad(\alpha\downarrow0).
    $$
    Nevertheless, $T$ has no invariant half-line of any direction.
\end{theorem}

\begin{proof}
    The first coordinate has the variational representation
    $$
        T_1(x,y)=\min_{0\leq p\leq1}
        \left\{px+(1-p)y+p\log p+(1-p)\log(1-p)-\log2\right\},
    $$
    with $0\log0=0$.
    Indeed, differentiation in $p$ gives the minimizer
    $$
        p=\frac{e^{-x}}{e^{-x}+e^{-y}},
    $$
    and substitution gives the stated formula for $T_1$.
    Thus the first state has control set $[0,1]$, transition probabilities $(p,1-p)$ and continuous cost
    $$
        r(p)=p\log p+(1-p)\log(1-p)-\log2.
    $$
    This cost takes values in $[-\log4,-\log2]$.
    The second state is absorbing and has zero cost.
    In particular, the minimum is attained on a compact control set.

    Monotonicity and additive homogeneity follow directly.
    The variational formula gives coordinatewise concavity, and the explicit logarithmic formula gives real analyticity.
    For completeness, the first row of the Jacobian is $(p,1-p)$ and the second is $(0,1)$, so its operator norm in the maximum norm is one.

    Under the change of variables $z=e^{-x}$ and $w=e^{-y}$, the operator becomes the linear map
    $$
        (z,w)\mapsto(2z+2w,w).
    $$
    Its powers give, for every integer $n\geq0$,
    $$
        T^n(x,y)=
        \left(-\log\bigl(2^ne^{-x}+2(2^n-1)e^{-y}\bigr),y\right).
    $$
    Consequently,
    $$
        T^n(x,y)-n\eta
        =\left(-\log\bigl(e^{-x}+2(1-2^{-n})e^{-y}\bigr),y\right),
    $$
    which proves the finite-horizon convergence.
    In fact, for $n\geq1$ the error is bounded uniformly in $(x,y)$ by
    $$
        0\leq\log\frac{e^{-x}+2e^{-y}}{e^{-x}+2(1-2^{-n})e^{-y}}
        \leq-\log(1-2^{-n}).
    $$
    In particular, $T^n(0)-n\eta\to(-\log3,0)$.

    Suppose that an invariant half-line exists, with base $u$ and direction $\theta$.
    Induction gives $T^n(u)=u+n\theta$.
    The formula for the iterates therefore forces $\theta=\eta$.
    However, for every finite $u=(u_1,u_2)$,
    $$
        T_1(u)=-\log(2e^{-u_1}+2e^{-u_2})
        <u_1-\log2,
    $$
    so $T(u)\ne u+\eta$.
    This contradicts the half-line identity at $s=0$.

    Finally, $z\mapsto T((1-\alpha)z)$ is a contraction with constant $1-\alpha$.
    The discounted fixed point $v_\alpha$ thus exists and is unique.
    Its second coordinate is zero, so write $v_\alpha=(-w_\alpha,0)$.
    The first-coordinate equation yields
    $$
        \alpha w_\alpha
        =\log2+\log\bigl(1+e^{-(1-\alpha)w_\alpha}\bigr).
    $$
    In particular, $w_\alpha\geq(\log2)/\alpha$, and hence
    $$
        0\leq w_\alpha-\frac{\log2}{\alpha}
        \leq\frac1\alpha
        \exp\left(-\frac{(1-\alpha)\log2}{\alpha}\right)
        \longrightarrow0.
    $$
    In particular, the discounted correction is $o(\alpha^k)$ for every $k>0$.
\end{proof}

A common translation makes the costs nonnegative and the drift strictly positive.

\begin{remark}
    Let $T_c=T+c\one$ for a scalar $c$.
    Additive homogeneity gives
    $$
        T_c^n(x)=T^n(x)+nc\one,
        \qquad v_{\alpha,c}=v_\alpha+\frac c\alpha\one.
    $$
    Moreover, an invariant half-line for $T_c$ with direction $\theta$ would give one for $T$ with direction $\theta-c\one$.
    For $c=\log4$ the first-state costs become
    $$
        p\log p+(1-p)\log(1-p)+\log2\in[0,\log2],
    $$
    and the absorbing-state cost becomes $\log4$.
    The drift is then $(\log2,\log4)$, with both coordinates strictly positive.
    Both centered limits of Theorem~\ref{thm:bellman-counterexample} are unchanged, and no invariant half-line exists.
\end{remark}

\section{The limiting operator and the periods}\label{sec:periods}

Assume throughout this section that $(w_n)$ is bounded.
For $t\geq0$ define
$$
    F_t(x)=T(x+t\eta)-(t+1)\eta.
$$
Thus $w_{n+1}(x)=F_n(w_n(x))$.
The operators $F_t$ need not stabilize, as Section~2 shows.

\begin{lemma}\label{lem:limit}
    The maps $F_t$ increase pointwise to a finite Bellman operator $F$ with a fixed point.
    Moreover,
    \begin{equation}\label{eq:equiv}
        F(x+s\eta)=F(x)+s\eta\qquad(s\in\R).
    \end{equation}
    For every fixed point $u$ of $F$,
    \begin{equation}\label{eq:bounds}
        \alpha\sum_{n\geq1}(1-\alpha)^{n-1}w_n
        \ \leq\ b_\alpha\ \leq\ u-(\min_i u_i)\one.
    \end{equation}
\end{lemma}

\begin{proof}
    For $n\leq t<n+1$, comparison with $T(T^n(0))$ gives
    $$
        \norm{F_t(x)}_\infty\leq
        \norm{x}_\infty+2\norm{\eta}_\infty+
        \norm{w_n}_\infty+\norm{w_{n+1}}_\infty.
    $$
    Each coordinate of $F_t(x)$ is concave in $t$.
    A concave function bounded on a half-line is nondecreasing there.
    The limit $F$ thus exists, inherits the Bellman properties, and satisfies \eqref{eq:equiv} by shifting $t$.
    Convergence is uniform on compact sets by nonexpansiveness.

    Let $\Omega$ be the set of cluster points of $(w_n)$.
    It is nonempty and compact, and $F(\Omega)=\Omega$.
    Indeed, one obtains the forward inclusion by passing to the limit in $w_{n+1}=F_n(w_n)$ and the reverse inclusion by extracting a convergent subsequence of predecessors.
    The coordinatewise maximum $z=\sup\Omega$ satisfies $F(z)\geq z$.
    The iterates $F^k(z)$ increase and stay bounded, since their distance to the orbit of any point of $\Omega$ is bounded.
    Their limit is a fixed point.

    Set $\beta=1-\alpha$ and $a=\alpha\sum_{n\geq1}\beta^{n-1}T^n(0)$.
    The series converges absolutely.
    By concavity,
    $$
        T(\beta a)
        =T\left(\alpha\sum_{n\geq0}\beta^n T^n(0)\right)
        \geq\alpha\sum_{n\geq0}\beta^n T^{n+1}(0)=a.
    $$
    Here one may assign the remaining weight of each truncation to zero and pass to the limit.
    Iteration gives $v_\alpha\geq a$, proving the lower bound in \eqref{eq:bounds}.
    For the other bound, write $u'=u-(\min_i u_i)\one$.
    The map $x\mapsto F_{\beta/\alpha}(\beta x)$ is a monotone contraction with fixed point $b_\alpha$.
    Since $u'\geq0$ and $F_{\beta/\alpha}(\beta u')\leq F(u')=u'$, the upper bound follows.
\end{proof}

We now transfer a period of the limit map to the original centered sequence.
The one-sided comparison $F_n\leq F$ is essential to this step.

\begin{lemma}\label{lem:transfer}
    If $F^{kp}(y)$ converges as $k\to\infty$ for every $y$ and some integer $p\geq1$, then $w_{kp+r}(x)$ converges for every $x$ and $0\leq r<p$.
\end{lemma}

\begin{proof}
    Fix $x$.
    The sequence $(w_n(x))$ is bounded because $\norm{w_n(x)-w_n}_\infty\leq\norm{x}_\infty$.
    Its cluster set $\Omega_x$ satisfies $F(\Omega_x)=\Omega_x$ as before.
    The convergence of $F^{kp}$ is uniform on $\Omega_x$ by compactness and nonexpansiveness.
    Hence
    $$
        \sup_{y\in\Omega_x}\norm{F^p(y)-y}_\infty
        =\sup_{z\in\Omega_x}\norm{F^{(k+1)p}(z)-F^{kp}(z)}_\infty
        \longrightarrow0.
    $$
    In particular, $F^p$ fixes every cluster point.

    Let $y$ be a cluster point along one residue class modulo $p$.
    For every $\varepsilon>0$ we can choose $n$ in that class with $w_n(x)\leq y+\varepsilon\one$.
    Since $F_j\leq F$ for all $j$, monotonicity gives
    $$
        w_{n+kp}(x)\leq F^{kp}(y+\varepsilon\one)=y+\varepsilon\one
        \qquad(k\geq0).
    $$
    Every cluster point along this class is therefore at most $y$.
    As $y$ was arbitrary, there is just one.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:periods}]
    Lemma~\ref{lem:limit} gives boundedness of $b_\alpha$.
    Apply the convex spectral theorem \cite[Theorem~1.1(4)]{AkGa2001} to $G(y)=-F(-y)$.
    This is a convex monotone additively homogeneous map with a fixed point $v$.
    It follows that $G^{kp}$, hence also $F^{kp}$, converges pointwise for $p$ equal to the cyclicity of the critical graph of $G$.

    We recall the definition to track the role of $\eta$.
    The critical graph is the union of the graphs on final classes of the stochastic matrices $P$ satisfying
    $$
        G(y)-G(v)\geq P(y-v)\qquad(y\in\R^d).
    $$
    A final class is a strongly connected component with no outgoing edge.
    By \eqref{eq:equiv}, substituting $y=v\pm\eta$ gives $P\eta=\eta$.
    On a final class a harmonic vector is constant, by propagation of its maximum.
    Consequently each edge of the critical graph joins states of equal drift.

    The cyclicity is the least common multiple of the cyclicities of its strongly connected components.
    Each component has cyclicity equal to the greatest common divisor of its cycle lengths, at most its number of vertices.
    We may therefore take one permutation cycle of that length inside each component and fix every remaining state.
    The resulting permutation preserves $\eta$ and has order $p$.
    Lemma~\ref{lem:transfer} proves the assertion about the iterates.

    The least period of a periodic limit divides $p$ and so is the order of a power of this permutation.
    Conversely, take any permutation matrix $P$ satisfying $P\eta=\eta$, and choose $a$ with pairwise distinct coordinates.
    The affine Bellman operator
    $$
        T(x)=Px+\eta+a-Pa
    $$
    has $w_n=a-P^na$, of least period exactly the order of $P$.
\end{proof}

\section{Two states}\label{sec:two}

For two different drift coordinates the converse question reduces to the tail of a single convex function.
Here we start with the weaker hypothesis of a limiting average.

\begin{theorem}\label{thm:tail}
    Let $d=2$ and suppose $T^n(0)/n\to\eta$ with $\Delta=\eta_2-\eta_1>0$.
    Then
    \begin{equation}\label{eq:normal}
        T(x,y)=(x+\eta_1-h(y-x),y+\eta_2),
    \end{equation}
    where $h:\R\to[0,\infty)$ is convex, nonincreasing, $1$-Lipschitz and tends to zero at $+\infty$.
    The following criteria hold.
    \begin{enumerate}
        \item $T$ admits an invariant half-line if and only if $h$ vanishes on a tail.
        \item $(w_n)$ is bounded if and only if $\int_0^\infty h(s)\,ds<\infty$.
        In this case $w_n(x,y)$ converges for every $(x,y)$.
        \item The family $b_\alpha$ is bounded if and only if $s h(s)$ is bounded for $s\geq0$.
        For $L\in[0,\infty)$,
        $$
            b_\alpha\to(-L/\Delta,0)
            \quad\Longleftrightarrow\quad
            s h(s)\to L\quad(s\to\infty).
        $$
    \end{enumerate}
\end{theorem}

\begin{proof}
    Write $s=y-x$ and
    $$
        a(s)=T_1(0,s),\qquad c(s)=T_2(0,s)-s.
    $$
    By additive homogeneity the increments of the coordinates are $a(s)$ and $c(s)$.
    Both functions are concave, $a$ is nondecreasing and $c$ is nonincreasing.
    Along the orbit of zero the coordinate difference $s_n$ satisfies $s_n/n\to\Delta$.
    Thus $a(s_n)$ and $c(s_n)$ have limits in the extended reals.
    Their Ces\`aro means tend to $\eta_1$ and $\eta_2$, respectively, so their limits are finite and equal to these numbers.
    A nonincreasing concave function on the line with finite limit at $+\infty$ is constant.
    Hence $c=\eta_2$, and $h=\eta_1-a$ has the required properties.

    Nonexpansiveness forces every invariant half-line to have direction $\eta$, by comparing its integer iterates with those of zero.
    In \eqref{eq:normal} the half-line identity is equivalent to $h(s_0+t\Delta)=0$ for every $t\geq0$, for some $s_0$.

    For any starting point the second centered coordinate is constant, and the first decreases by $h(s_n)$ at step $n$.
    Again $s_n/n\to\Delta$ by nonexpansiveness.
    For large $n$,
    $$
        h(2n\Delta)\leq h(s_n)\leq h(n\Delta/2).
    $$
    The integral test proves the second assertion.

    Write $\beta=1-\alpha$.
    The discounted equation gives $b_\alpha=(-D_\alpha,0)$ with
    \begin{equation}\label{eq:profile}
        \alpha D_\alpha=h(s_\alpha),\qquad
        s_\alpha=\beta(\Delta/\alpha+D_\alpha).
    \end{equation}
    In particular, $D_\alpha\geq0$, $s_\alpha\to\infty$, and $\alpha s_\alpha\to\Delta$.
    Thus $s_\alpha h(s_\alpha)=(\alpha s_\alpha)D_\alpha$.
    The solution $v_\alpha$ depends continuously on $\alpha$ by the contraction estimate locally on $(0,1)$.
    Hence $s_\alpha$ traverses a whole tail on every interval $0<\alpha<\varepsilon$.
    This proves both directions of the last assertion.
\end{proof}

Since $h$ is nonincreasing, integrability implies $s h(s)\to0$ by integration over $[s/2,s]$.

The criteria distinguish three rates already for compact controls.
The next examples also show that endpoint singularities of entropy costs are unnecessary.

\begin{example}\label{ex:polynomial}
    Put $p(a)=a^3(4-3a)$ and $q(a)=6a^2(1-a)^2$ for $0\leq a\leq1$.
    Use \eqref{eq:normal} with $\eta=(1,2)$ and
    $$
        h(s)=\max_{0\leq a\leq1}\{q(a)-s p(a)\}.
    $$
    The first row in \eqref{eq:control} is $(1-p(a),p(a))$ and the cost is $1-q(a)\geq5/8$.
    On $(0,1)$ we have
    $$
        p'(a)=12a^2(1-a),\qquad
        \frac{q'(a)}{p'(a)}=\frac1a-\frac1{1-a}.
    $$
    The ratio decreases strictly from $+\infty$ to $-\infty$ with negative derivative.
    Its inverse $a(s)$ is analytic and is the unique maximizer.
    Thus $h$ is real analytic and strictly positive on $\R$.
    As $s\to\infty$, $a(s)\sim1/s$, whence $h(s)\sim2/s^2$.
    The gap grows at least linearly by \eqref{eq:normal}, so the limiting average is $\eta$.
    Theorem~\ref{thm:tail} gives convergence of both corrections and excludes an invariant half-line.
\end{example}

\begin{example}\label{ex:separation}
    On $s\geq0$ take either
    $$
        h(s)=\frac{1}{1+s}
        \qquad\text{or}\qquad
        h(s)=\frac{1}{(e+s)\log(e+s)},
    $$
    where $e=\exp(1)$.
    Extend each function to $s<0$ by its tangent at zero.
    Both are convex and decreasing with slope in $[-1,0]$, as follows by differentiation.
    In \eqref{eq:normal} take $\eta=(2,3)$.
    Again the gap grows at least linearly and $h$ tends to zero.
    Both integrals diverge, whereas $b_\alpha$ converges to $(-1,0)$ and $(0,0)$, respectively.

    For a compact realization put $p_0=-h'(0)$ and $m(p)=\inf_{s\geq0}(h(s)+ps)$ for $0\leq p\leq p_0$.
    This function is continuous for $p>0$ by local uniform boundedness of the minimizing arguments, and tends to $m(0)=0$ at zero by testing any fixed large $s$.
    The supporting lines, including the tangent at zero, give
    $$
        h(s)=\max_{0\leq p\leq p_0}(m(p)-ps)\qquad(s\in\R).
    $$
    Thus the first row is $(1-p,p)$ with cost $2-m(p)\geq1$.
\end{example}

\section{Prescribing the discounted cluster set}\label{sec:realization}

We first prove the restriction in Theorem~\ref{thm:clusters}.
We then construct the interior states independently, coupling all of them to the same two absorbing states.
The control at an interior state specifies a probability of leaving and a small increase in expected drift conditional on leaving.

\subsection{The necessary bounds}

Suppose \eqref{eq:prescribed} holds.
Then $T(w+t\eta)=w+(t+1)\eta$ for all integers $t\geq1$.
In fact it holds for all real $t\geq1$ since $F_t(w)$ is nondecreasing by Lemma~\ref{lem:limit}.
Thus $F(w)=w$, and \eqref{eq:bounds} gives
\begin{equation}\label{eq:box}
    w\leq b_\alpha\leq w+B\one.
\end{equation}

For $i=0,m+1$ and all $x$ in a fixed bounded set, we have
\begin{equation}\label{eq:ends}
    T_i(x+t\eta)=x_i+(t+1)\eta_i
\end{equation}
for all sufficiently large $t$, uniformly in $x$.
Indeed, compare $x+t\eta$ with
$$
    w+(t\pm A)\eta+(x_i-w_i\mp A\eta_i)\one.
$$
Both vectors agree with $x+t\eta$ in coordinate $i$.
For large fixed $A$ they bracket it coordinatewise because the numbers $\eta_j-\eta_i$, $j\ne i$, all have the same strict sign.
For $t\geq1+A$ their images agree in coordinate $i$ by the half-line identity and additive homogeneity.
This proves \eqref{eq:ends}.
Taking $x=\beta b_\alpha$ and $t=\beta/\alpha$ gives $b_{\alpha,i}=\beta b_{\alpha,i}$, hence $b_{\alpha,i}=0$ for small $\alpha$.

The cluster set is nonempty, compact and connected, being the intersection of the nested compact connected sets
$$
    \overline{\{b_\alpha:0<\alpha<1/k\}}\qquad(k\geq2).
$$
Here we used \eqref{eq:box} and continuity in $\alpha$.
This proves necessity.

\subsection{One interior state}

For a smooth function $g:[0,\infty)\to\R$ with $g'(t)\to0$ and all positive-order derivatives bounded, put
\begin{equation}\label{eq:q}
    a(r)=\exp(g(\log(1/r))),\qquad
    q(r)=\frac{\delta r a(r)}{\delta+r a(r)}
    \quad(0<r\leq1),\qquad q(0)=0,
\end{equation}
where $\delta>0$.
Since $g(t)=o(t)$ we have $r a(r)\to0$ as $r\downarrow0$.
Also $q$ is increasing near zero, since the derivative of $r a(r)$ is $a(r)(1-g'(\log(1/r)))$.
Define
$$
    D(a)=(\sqrt{B+a}-\sqrt a)^2,\qquad
    D(0)=B,\quad D(+\infty)=0.
$$
The following maximization will determine the discounted correction.

\begin{lemma}\label{lem:scale}
    For $\beta=1-\alpha$ let
    $$
        d_\alpha=\max_{0\leq r\leq1}
        \frac{r\bigl(B-(\beta/\alpha)q(r)\bigr)}{\alpha+\beta r}.
    $$
    Then $d_\alpha-D(a(\alpha))\to0$ as $\alpha\downarrow0$.
\end{lemma}

\begin{proof}
    It suffices to take any sequence along which $a(\alpha)\to A\in[0,+\infty]$.
    For $u$ in a compact subinterval of $(0,\infty)$,
    $$
        \log\frac{a(\alpha u)}{a(\alpha)}
        =g(\log(1/\alpha)-\log u)-g(\log(1/\alpha))\to0
    $$
    uniformly by the derivative assumption.
    Therefore $q(\alpha u)/\alpha\to Au$ locally uniformly for finite $A$, and tends to infinity locally uniformly for $A=+\infty$.

    With $r=\alpha u$ the objective is
    $$
        \frac{u}{1+\beta u}\left(B-\beta\frac{q(\alpha u)}{\alpha}\right).
    $$
    It is at most $Bu$ and at most $B$, the latter because $\alpha+\beta r\geq r$.
    If $0<A<\infty$, choose $M>B/A$.
    For small $\alpha$ the objective is negative for $r\geq\alpha M$, by monotonicity of $q$ near zero and its positive minimum on each compact interval away from zero.
    We may pass to the maximum on $0\leq u\leq M$, using the bound $Bu$ near zero and the value zero there.
    Differentiation gives
    $$
        \lim d_\alpha=\max_{u\geq0}\frac{Bu-Au^2}{1+u}
        =D(A).
    $$
    For $A=+\infty$ the argument gives $\limsup d_\alpha\leq BM$ for every $M>0$.
    Hence $d_\alpha\to0$.
    If $A=0$, testing each fixed $u>0$ gives $\liminf d_\alpha\geq Bu/(1+u)$.
    Letting $u\to\infty$ completes this case.
    The subsequence criterion now proves the lemma.
\end{proof}

\subsection{A path in the cube}

Set $\Phi(z)=D(\exp z)$ for $z\in\R$.
This is a decreasing homeomorphism onto $(0,B)$.

\begin{lemma}\label{lem:path}
    For every nonempty compact connected $C\subseteq[0,B]^m$ there exist smooth functions $g_i$ as in \eqref{eq:q} such that
    $$
        t\mapsto(\Phi(g_1(t)),\ldots,\Phi(g_m(t)))
    $$
    has cluster set $C$ at infinity.
\end{lemma}

\begin{proof}
    First choose a sequence $z_k\in(0,B)^m$ with cluster set $C$ and $\norm{z_{k+1}-z_k}_\infty\to0$.
    Indeed, for each $j\geq1$ visit a finite $1/j$-net of $C$ by a finite $1/j$-chain in $C$ starting and ending at a fixed point of $C$.
    Such chains exist because the equivalence classes of chain connectivity at any positive scale are relatively open and closed in $C$.
    Concatenate these lists, perturbing the points in list $j$ by less than $1/j$ into the open cube.

    Apply $\Phi^{-1}$ coordinatewise to $z_k$ to obtain $y_k$.
    Join $y_k$ to $y_{k+1}$ on consecutive time intervals of lengths
    $$
        L_k=k(1+\norm{y_{k+1}-y_k}_\infty),\qquad k\geq1.
    $$
    On each interval use $y_k+\psi(s)(y_{k+1}-y_k)$, where $s$ is time rescaled to $[0,1]$ and $\psi$ is a fixed smooth nondecreasing function equal to zero near zero and one near one.
    This defines a smooth vector function $g$ on $[0,\infty)$.
    Its derivative of each order $j\geq1$ is bounded on interval $k$ by $\norm{\psi^{(j)}}_\infty/k$.
    After applying $\Phi$ each coordinate lies between the corresponding coordinates of $z_k$ and $z_{k+1}$.
    Hence the path has exactly the required cluster set, even if $C$ is not path connected.
\end{proof}

\subsection{The Bellman operator}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:clusters}]
    Write $h=m+1$ for the last state.
    The states $0,h$ are absorbing with costs $\eta_0,\eta_h$.
    Use Lemma~\ref{lem:path} with $C=-K$ and define $q_i$ by \eqref{eq:q} with $g=g_i$ and $\delta=\eta_h-\eta_i$.
    Put
    $$
        \lambda_i(r)=\frac{\eta_i+q_i(r)-\eta_0}{\eta_h-\eta_0}.
    $$
    For $1\leq i\leq m$ let
    \begin{equation}\label{eq:star}
        \begin{split}
            T_i(x)=\eta_i+\min_{0\leq r\leq1}\big\{
                &-Br+(1-r)x_i\\
                &+r\big((1-\lambda_i(r))x_0+\lambda_i(r)x_h\big)\big\}.
        \end{split}
    \end{equation}
    We have $0<\lambda_i(r)<1$ and the cost $\eta_i-Br$ is positive.
    Conditional on leaving, the expected drift is $\eta_i+q_i(r)$.
    Taking $r=1$ gives the minimum at $x=0$, so $T(0)=\eta+w$.
    At $x=w+s\eta$ the expression including $\eta_i$ reduces to
    $$
        -B+(s+1)\eta_i+srq_i(r).
    $$
    Its minimum occurs at $r=0$ for every $s\geq0$.
    This proves \eqref{eq:ray} and \eqref{eq:prescribed}.

    The discounted corrections of the absorbing states are zero.
    For $d_{\alpha,i}=-b_{\alpha,i}$, substitution in \eqref{eq:star} yields
    $$
        d_{\alpha,i}=\max_{0\leq r\leq1}
        \{Br+\beta(1-r)d_{\alpha,i}-(\beta/\alpha)r q_i(r)\}.
    $$
    Moving the term containing $d_{\alpha,i}$ to the left for each $r$ and using equality at a maximizing $r$ gives
    $$
        d_{\alpha,i}=\max_{0\leq r\leq1}
        \frac{r\bigl(B-(\beta/\alpha)q_i(r)\bigr)}{\alpha+\beta r}.
    $$
    Lemma~\ref{lem:scale} shows that the vector of these $m$ numbers differs by $o(1)$ from the path in Lemma~\ref{lem:path} at $t=\log(1/\alpha)$.
    Its cluster set is $-K$, proving the assertion for $b_\alpha$.

    Finally parametrize the control by $u\in[0,1]$ using the surjection
    $$
        r(u)=\exp(1-1/u)\quad(u>0),\qquad r(0)=0.
    $$
    Both $r(u)$ and $r(u)a_i(r(u))$ extend smoothly by zero at $u=0$.
    Indeed, the second exponential has exponent $1-1/u+g_i(1/u-1)=-1/u+o(1/u)$.
    At every derivative order it is multiplied by a factor bounded by a polynomial in $1/u$, by the derivative bounds on $g_i$.
    Consequently the transition probabilities and costs in this parametrization are $C^\infty$ up to the endpoints.
    The absorbing states may use the same control interval with constant data.
\end{proof}

\begin{example}\label{ex:three}
    For an explicit three-state example take $B=1$, $\eta=(2,3,4)$, and
    $$
        g_1(t)=\sqrt{1+t}\,\sin(\log(1+t)).
    $$
    This function satisfies the derivative assumptions and has arbitrarily large positive and negative excursions.
    By continuity $\Phi(g_1(t))$ has cluster set $[0,1]$.
    For the operator \eqref{eq:star} we therefore have
    $$
        T^n(0)=(2n,3n-1,4n)\quad(n\geq1),\qquad
        \mathcal C(T,\eta)=\{0\}\times[-1,0]\times\{0\}.
    $$
\end{example}

\subsection{Comparison with other discount phenomena}

Grand-Cl\'ement, Petrik and Vieille \cite[Theorem~4.4 and Appendix~H]{GrPeVi2025} also use two absorbing states and probabilities of leaving a third state.
Their construction produces infinitely many changes of the optimal action in a robust decision problem.
Here a single minimization determines the value and it is the centered value itself whose cluster set is prescribed.
In \cite[Proposition~G.3]{WaAt2026}, Wang and Atia use a small probability of reaching a state of higher gain to obtain slow convergence of the normalized finite-horizon values.
Their deviations from linear growth are unbounded, whereas \eqref{eq:prescribed} has constant deviation from the first step.

Ishii \cite[Theorem~1]{Is2022HJ} obtains bounded nonconvergent solutions of a two-component discounted system with monotone coupling functions.
That theorem imposes monotonicity on the couplings.
Our convergence result for two states uses concavity in the value coordinates.
In particular this gives the convexity in the coupling variable required by the convergence theorem of Ishii and Jin \cite[Theorem~16]{IsJi2020} in the scalar-drift case, as we explain next.

\section{The coordinates that must converge}

We first recall the scalar-drift case after subtracting the common drift.
For a Bellman operator $S$ with a fixed point, the solutions $z_\alpha=S(\beta z_\alpha)$ converge as $\alpha\downarrow0$.
Indeed, on a flat torus take
$$
    H_i(p,u)=|p|^2+u_i-S_i(u).
$$
These Hamiltonians satisfy (H1)--(H4) of \cite{IsJi2020}.
Coercivity in $p$ and joint convexity are immediate.
If $u_i-v_i=\max_j(u_j-v_j)$, then $S_i(u)-S_i(v)\leq u_i-v_i$ by comparison, giving monotonicity.
A fixed point is a spatially constant solution at zero discount.
For discount $\alpha/\beta$, the constant solution is $\beta z_\alpha$, so \cite[Theorem~16]{IsJi2020} applies.

Here is a short finite-dimensional proof of the same fact.
By nonexpansiveness, comparison with a fixed point $v$ gives $\norm{z_\alpha-v}_\infty\leq\norm{v}_\infty$.
Let $x,y$ be two cluster points, both fixed by $S$.
Along a sequence with $z_\alpha\to x$, choose a supergradient matrix $P_\alpha$ of $S$ at $\beta z_\alpha$.
That is,
$$
    S(u)\leq z_\alpha+P_\alpha(u-\beta z_\alpha)\qquad(u\in\R^d).
$$
Such matrices exist by concavity on the whole space and are stochastic by monotonicity and additive homogeneity.
Using $u=y$ and the nonnegative inverse $(I-\beta P_\alpha)^{-1}=\sum_{k\geq0}\beta^kP_\alpha^k$ gives
$$
    z_\alpha-y\geq-Q_\alpha y,\qquad
    Q_\alpha=\alpha(I-\beta P_\alpha)^{-1}P_\alpha.
$$
Both $P_\alpha$ and $Q_\alpha$ are stochastic.
Pass to a further subsequence with limits $P,Q$.
Then $QP=Q$ by the resolvent identity, and $P$ is a supergradient matrix at $x$.
For any $0<\gamma<1$ we have
$$
    z_\gamma\leq x+P((1-\gamma)z_\gamma-x).
$$
Multiplying by $Q$ gives $Qz_\gamma\leq0$, hence $Qy\leq0$.
Thus $x-y\geq-Qy\geq0$.
Interchanging $x,y$ proves convergence.

\begin{proof}[Proof of Theorem~\ref{thm:forced}]
    Write $M=\max_j\eta_j$ and $J=\{j:\eta_j=M\}$.
    For $i\in J$ and $t\geq0$,
    $$
        T_i(x+t(\eta-M\one))=T_i(x).
    $$
    Indeed, monotonicity of $T$ gives the upper bound, and $F_t(x)\geq F_0(x)$ from Lemma~\ref{lem:limit} gives the lower bound.
    If $x,y$ agree on $J$, the shifted argument on the left is at most $y$ for sufficiently large $t$.
    Interchanging $x,y$ shows that $T_J$ depends only on the coordinates in $J$.
    The induced Bellman operator $S=T_J-M\one$ on $\R^J$ has a fixed point by Lemma~\ref{lem:limit}, since $F_t$ on this block is just $S$.
    The discounted corrections on $J$ satisfy $z_\alpha=S(\beta z_\alpha)$ and hence converge.

    Now let $i$ be the unique minimum.
    Put $v=\eta-\eta_i\one$ and $h(t)=\eta_i-T_i(tv)$.
    The function $h$ is nonincreasing.
    For $x$ in any fixed bounded set, choose $C>0$ with
    $$
        x_i\one-Cv\leq x\leq x_i\one+Cv.
    $$
    This is possible since $v_j>0$ for $j\ne i$.
    Consequently
    $$
        x_i-h(t-C)\leq F_{t,i}(x)\leq x_i-h(t+C).
    $$
    Taking $x$ to be a fixed point of $F$ shows that $h(t)\to0$.
    In particular $h\geq0$.
    Choose $C$ valid for all $w_n$ and $\beta b_\alpha$, which are bounded by hypothesis and Theorem~\ref{thm:periods}.
    As $w_{n+1,i}\leq w_{n,i}-h(n+C)$, the series $\sum_{n\geq0}h(n+C)$ converges.
    Monotonicity then gives $t h(t)\to0$.
    Applying the bounds to $b_\alpha=F_{\beta/\alpha}(\beta b_\alpha)$ yields
    $$
        0\leq-\alpha b_{\alpha,i}\leq h(\beta/\alpha-C)=o(\alpha).
    $$
    This proves convergence to zero.

    Finally, if $i$ satisfies neither condition, there are distinct states $j,i,k$ with $\eta_j\leq\eta_i<\eta_k$.
    Make every state except $i$ absorbing with cost equal to its drift.
    Use \eqref{eq:star} at $i$ with endpoints $j,k$, $B=1$ and $\delta=\eta_k-\eta_i$.
    The construction still works when $\eta_j=\eta_i$, since then $\lambda_i(0)=0$ is allowed.
    No positivity of costs is needed here.
    The orbit has constant deviation $-1$ at $i$ and zero elsewhere from the first step.
    Lemmas~\ref{lem:scale} and~\ref{lem:path} realize the prescribed interval at $i$, and all other discounted corrections vanish.
    Choosing a nondegenerate interval proves necessity.
\end{proof}

\end{document}